\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\fi

\newtheorem{theorem}{Theorem}

\newcommand{\one}{\mathbf 1}
\hypersetup{pdftitle={Local sieve geometry and reciprocal phases},pdfauthor={Jinhang Qiu}}
\title{Local sieve geometry and reciprocal phases}
\author{Jinhang Qiu}\date{}
\newcommand{\doi}[1]{DOI: \href{https://doi.org/#1}{\texttt{#1}}}
\begin{document}
\maketitle\vspace{-2.6em}
\begin{abstract}
We determine the threshold for a charged two-coordinate sieve problem and
its critical asymptotic. We give a dual certificate for bounding two-prime
terms using one-prime information and an example where dynamic
reciprocal phases force a large Fourier $\ell^1$ norm. These results
are separate from the numerical audit of a bounded-gap argument.
They make no new prime-gap claim. The uncharged spectral problem
and the basic large-sieve input have known precedents, which we
separate from the derived charged formulas and the scoped bounds.
\end{abstract}

\section{A charged two-coordinate threshold}
Let $T=\{(x,y):x,y\ge0,\ x+y\le1\}$. For $f\in L^2(T)$ let $E_xf(y)$ be the
integral of $f$ in the other variable, with $E_y$ defined symmetrically.
For $0<U\le1$ and $\alpha\ge0$ put
\[
 M(U,\alpha)=\sup_{f\ne0}
 \frac{\|\one_{[0,U]}E_xf\|_2^2+\|\one_{[0,U]}E_yf\|_2^2-
       \alpha |\int_T f|^2}{\|f\|_2^2}.
\]
The uncharged interpolation $M(U,0)$ is a form of the two-variable
truncated problem in Polymath8b, Section 6 \cite{PWM}. The charge is
a penalty on the double erasure, not a claim about prime-pair
distribution.

\begin{theorem}\label{thm:phase}
Define $B_U,Q_U$ by
\[
(B_U,Q_U)=
\begin{cases}
(U^2/2,U),&0<U\le1/2,\\[2pt]
\left(\dfrac{U+aL}{4(1+aL)},\dfrac{1+2aL}{2(1+aL)}\right),
 &1/2<U<1,\quad a=1-U,\quad L=\log(U/a),\\[4pt]
(1/4,1/2),&U=1.
\end{cases}
\]
Then $M(U,\alpha)>1$ exactly when $\alpha<\alpha_c(U)$, where
$\alpha_c(U)=2/(3-4 B_U)$; otherwise $M(U,\alpha)=1$.
For fixed $U$, as $\alpha\uparrow\alpha_c(U)$ from below,
\begin{equation}\label{eq:critical}
 (\alpha_c(U)-\alpha)\log\frac{U}{M(U,\alpha)-1}
 \longrightarrow 2\alpha_c(U)^2(1-Q_U)^2 .
\end{equation}
In particular the uncut critical cost is $1$ and its asymptotic
constant is $1/2$.
\end{theorem}
\begin{proof}
Antisymmetrize a zero-mean function supported in $(0,\epsilon)$
against the indicator of $[\epsilon,1-\epsilon]$. The double
integral vanishes and the ratio tends to $1$ as $\epsilon\downarrow0$,
so $M(U,\alpha)\ge1$. Indeed for $\epsilon<U$ the two strips
are disjoint up to null sets and the ratio is $1-2\epsilon$.

For $\lambda=1+b>1$, test $M(U,\alpha)\le\lambda$ by inverting
$\lambda I+\alpha|1\rangle\langle1|$ on $L^2(T)$ before testing
the two-erasure norm. Since $\|1\|_{L^2(T)}^2=1/2$, the
Sherman--Morrison formula gives
\[
 (\lambda I+\alpha|1\rangle\langle1|)^{-1}
 =\lambda^{-1}\left(I-\frac{\alpha}{\lambda+\alpha/2}
 |1\rangle\langle1|\right).
\]
On $L^2([0,U])\oplus L^2([0,U])$, the diagonal Gram blocks are
multiplication by $1-x$. The off-diagonal kernel is
$\one_{x+y\le1}$, or $1\otimes1-W$, where $W$ has kernel
$W(x,y)=\one_{x+y>1}$ on $[0,U]^2$. Its row integral is at
most $x$. Symmetry and
$2|g(x)\overline{g(y)}|\le |g(x)|^2+|g(y)|^2$ give
\[
 |\langle g,Wg\rangle|\le
 \int_0^U|g(x)|^2\!\int_0^U W(x,y)\,dy\,dx
 \le \langle g,xg\rangle .
\]
Thus $-xI\preceq W\preceq xI$, with $xI$ denoting multiplication by
$x$. On the antisymmetric sector $(g,-g)$ the charge vanishes. The
Gram operator is $(1-x)I-1\otimes1+W\preceq I$.

On the symmetric sector $(g,g)$, the adjoint of the two-erasure map
sends $(g,g)$ to $g(x)+g(y)$, which pairs with the constant $1$ on
$T$ as $2\langle g,1-x\rangle$ (extend $g$ by zero outside $[0,U]$).
For the unitary embedding $g\mapsto (g,g)/\sqrt2$ the pairing is
therefore $\sqrt2\langle g,1-x\rangle$. Its square gives the factor
$2$ in the correction $\kappa(1-x)\otimes(1-x)$ after multiplication
by $\lambda$. Write
\[
 R_b=(b+x)I+W\succeq bI,\qquad
 \kappa=\frac{2\alpha}{\lambda+\alpha/2}.
\]
The test is $R_b+\kappa(1-x)\otimes(1-x)\succeq1\otimes1$.
Define $P=\langle1,R_b^{-1}1\rangle$,
$Q=\langle1,R_b^{-1}x\rangle$, and $B=\langle x,R_b^{-1}x\rangle$.
The equivalent inverse-form inequality is
\[
 P-\frac{\kappa(P-Q)^2}{1+\kappa(P-2Q+B)}\le1.
\]
Its denominator is positive; multiplying it through gives
\begin{equation}\label{eq:det}
 1+\kappa(B-2Q+Q^2)+P[-1+\kappa(1-B)]\ge0.
\end{equation}
The inverse form strictly decreases in $\lambda$ and tends to $0$:
the operator being inverted has strictly positive derivative
since $\kappa'(\lambda)\ge-1/\lambda$ and $\|1-x\|^2\le1/3$.

Here are explicit evaluations and endpoint checks. For $U\le1/2$
use the multiplication operator $R_b=b+x$. For $U\ge1/2$ put
\[
 z=\frac{x+b}{1+2b},\quad z_0=\frac{1-U+b}{1+2b},\quad
 L_b=\log\frac{U+b}{1-U+b},\quad h(z)=1-z\log\frac{z}{1-z},\quad H_0=1+z_0L_b .
\]
If $J_f=(x+b)R_b^{-1}f$ then $J_f=f$ on $[0,1-U]$ and on
$[1-U,U]$,
\[
 J_1=\frac{h(z)}{H_0},\qquad J_x=\frac{x+b}{2}+
 \frac{1-U-b}{2H_0}h(z).
\]
At $x=1-U$, the boundary values follow from
$z_0/(1-z_0)=e^{-L_b}$ and $h(z_0)=H_0$. The derivative identity
$J_f'=f'-J_f(1-x)/(1+b-x)$ integrates to the equation for $R_b$
with those boundary values. To see the limits directly, write
$a=1-U$, $s=1+2b$, $D=2U-1$ and $G=\log((a+b)/b)$. Symmetry of
the overlap gives $\int_{z_0}^{1-z_0}\log(z/(1-z))\,dz=0$.
Integration by parts yields
$\int_a^U h(z)\,dx=D/2+s z_0(1-z_0)L_b$. Hence
\[
\begin{aligned}
 P&=G+L_b/H_0,\qquad Q=\tfrac12-bG+(a-b)L_b/(2H_0),\\
 B&=a^2/2+sD/4+\frac{a-b}{2H_0}
              \bigl(D/2+s z_0(1-z_0)L_b\bigr)-bQ .
\end{aligned}
\]
These formulas also apply at $U=1$, where $G=0$. For $U\le1/2$
one instead has $P=\log((U+b)/b)$, $Q=U-bP$, $B=U^2/2-bQ$.
In both regimes $P=\log(1/b)+O_U(1)$ and
$(Q,B)=(Q_U,B_U)+O_U(b\log(1/b))$ as $b\downarrow0$.

For $\alpha>0$, the limiting inverse form on the constant is
$1/\kappa_0+B_U$, with $\kappa_0=4\alpha/(2+\alpha)$. This gives
the threshold with strict monotonicity; for $\alpha=0$ the form
is $P\to\infty$. When $M>1$, equality holds in \eqref{eq:det}
for $\lambda=M$ alone among $\lambda>1$. At criticality the constant term in \eqref{eq:det} is
$\kappa_0(1-Q_U)^2$. The derivative in $\alpha$ of its coefficient
of $P$ there is $(1-B_U)8/(2+\alpha_c)^2$. The endpoint errors
in \eqref{eq:det} are $O_U(b\log^2(1/b))$. Finally $M-1\to0$ by norm
continuity in the rank-one price. Set $\kappa_c=4\alpha_c/(2+\alpha_c)$.
At equality in \eqref{eq:det}, divide the constant term by the negative
of the coefficient of $P$. Since $P/\log(U/b)\to1$ and
$\kappa_c(1-B_U)=1$, this gives the limit in \eqref{eq:critical}:
\[
 \frac{\kappa_c(1-Q_U)^2}{(1-B_U)\,8/(2+\alpha_c)^2}
 =\frac{\kappa_c^2(2+\alpha_c)^2}{8}(1-Q_U)^2
 =2\alpha_c^2(1-Q_U)^2 .
\]
\end{proof}

\paragraph{Related curvature control.}
For an ideal $k$-coordinate comparison, group the ordinary
Polymath row weights in pairs. On $\sum x_i=S\le1$, take
$w_i=1-S+kx_i$, so $\sum_i w_i=k$. Fix all but two coordinates
$x,y$ and let $L$ be the remaining length. The pair weight is
$w_i+w_j=2L+(k-2)(x+y)$. Scale by $L$ and apply the two erasures
to the input divided by the square root of the pair weight.
For $k>2$ the scaled two-output
Gram has multiplication part
$A(x)=\log(k/(2+(k-2)x))/(k-2)$ and off-diagonal kernel
$\one_{x+y\le1}/(2+(k-2)(x+y))$. Its upper norm $\lambda_k$
bounds the two squared output norms by $\lambda_k\int(w_i+w_j)|f|^2$.
Summing over pairs counts every output and every weight $k-1$ times.
This gives the global bound $k\lambda_k$ for the sum of squared
one-coordinate erasures divided by $\|f\|_2^2$ on the unit simplex.
The supplied exact Schur check gives $M_{36}<3.684015$
in the unweighted simplex problem, improving the elementary
$36\log36/35$ bound for this comparison only. We do not claim an
optimal bound or novelty for strictness by itself; compare
Ju's spectral work \cite{Ju}.

\section{A two-channel capacity for a pair upper bound}
Here the context is a fixed admissible tuple with a fixed regular
bounded root profile and physical root radius $\rho$. The prime
pair is at specified distinct slots $i,j$. Use squarefree, mutually coprime roots outside
a slowly growing presieve $W$ and harmonic weights
$q(u)=1/(B_\rho\varphi(u))$, where
$B_\rho=(\varphi(W)/W)\log(x^\rho)$. Erasure sums out a coordinate
with these weights. The companion notes give the harmonic limits. Suppose the ordinary root
Gram is available below a total length $\sigma<1/2$ and the
one-prime Gram in the other slots below length $\tau<1/4$,
with $\sigma>\rho$. These are classical comparison ranges for
fixed shifts and the usual slowly growing presieve; no two-prime
distribution is used.

For a retained row of length $t$, let $Q_0$ be its ordinary
harmonic mass for the two new coordinates of total length at most
$\sigma-t$ and $Q_1$ its harmonic mass for one coordinate up to
$\tau-t$. In the original normalization the one-prime norm costs
$\rho$ times the ordinary norm. For $0<\theta<1$ and prescribed
pair-erased value $m$ let $C=(1-\theta)Q_0+\theta Q_1/\rho$.
Spread $(1-\theta)m/C$ as a constant on the first domain and
$\theta m/(\rho C)$ on the second. The two lifts add to $m$
exactly after erasure. At a prime pair the two lifted amplitudes
therefore reconstruct the original amplitude. Weighted Cauchy
costs $1/(1-\theta)$ times the ordinary square and $1/\theta$
times the single-prime-conditioned square. The resulting row
cost is exactly $|m|^2/C$. With ordinary squared norm $I$ and limiting
pair marginal $J$, let $d\nu$ denote the limiting retained measure.
For $t\le\rho$, $Q_0$ and $Q_1$ have limits
$(\sigma-t)^2/(2\rho^2)$ and $(\tau-t)_+/\rho$, respectively.
Thus the limsup of the pair-weighted square divided by the ordinary
mean square is at most
\begin{equation}\label{eq:pair}
 \frac1I\int \frac{\rho^2|J(r)|^2}{
             (1-\theta)(\sigma-t)^2/2+\theta(\tau-t)_+}\,d\nu(r).
\end{equation}
The ordinary lane stays nonempty even where the one-prime lane
vanishes. This justifies the same fixed $\theta$ on rows with
varying $t$; a rowwise minimum of two final bounds is not the
argument. Common normalization explains the dimension difference.

For clarity, the conditional Gram is paid using Bombieri--Vinogradov
at moduli at most $W x^{2\tau}$ \cite{Bom,Pascadi}. Divisor weights are
absorbed by applying Cauchy--Schwarz to the discrepancy and using
a trivial discrepancy bound times a fixed divisor moment in one factor. At a prime $p$ outside the presieve the old basis
$1-p\one_{p\mid n+h_l}$ becomes
$(1+q_p)(1-(p-1)\one_{p\mid n+h_l})-q_p$, where $q_p=1/(p-1)$.
Dropping a prime in the transformed coefficients carries $O(q_p^2)$
including its harmonic weight. The centered local Gram among
remaining labels is $I-q_p\one\one^{\mathsf T}$; summable dropped
extensions and the usual harmonic overlap bounds preserve the
limiting diagonal. This identifies precisely the classical
one-prime input in \eqref{eq:pair}. Compare existing long-pair penalties
\cite{AY}; the present calculation concerns the capacity mixture,
not the idea of detecting gaps by subtracting a long pair.

On the fixed 37-slot (width-168) profile with $\rho=.296$ and $\sigma=.49999$, the supplied rational
checker gives, outward-rounding the display, ordinary-only
$[.01350780327,.01361358338]$ and mixed at $\theta=1/2$,
$\tau=.24999$, $[.01200759189,.01220126517]$. Conditional on the
recorded input $\ell^1$ approximation bound, reduction of this
\emph{certificate cost} is over $.00130653$. The checker includes
potential error in cells with stored mass zero. This is not a
measured prime-pair rate or a positive whole-gap certificate.

\section{Reciprocal phases: a positive mean-square comparison and a veto}
Write $e(t)=\exp(2\pi it)$ and $e_r(t)=e(t/r)$. For fixed shifts $\theta_i$ and positive integers $s_i,H_i$, put
$Q=\operatorname{lcm}_i s_i$ and fix $D\ge1$. On reduced points
$t/d$ with $d\sim D$ and $(d,Q)=1$, consider
$P_i=\sum_{1\le h\le H_i} a_{i,h}(d,t)e(h(t\overline{s_i}/d+\theta_i))$,
where the amplitude plus total variation along $h$ is at most 1.
Let $N=\sum_i(H_i-1)Q/s_i$ and let $m_0$ be the largest number of
representations of one integer as $\sum_i h_i Q/s_i$ in these
ranges. Then the sum of $\prod_i |P_i|^2$ over the reduced points
is $\ll (D^2+N)m_0\prod_i H_i$, with constant depending on the
number of slots. By Abel summation, each square is bounded by an absolute constant times
the sum of the squares of two Dirichlet kernels with shifts
separated by $1/(2H_i)$ (their sine and cosine numerators cover
each other). Expand the finite number of choices, replace $t$ by
$t\overline Q\pmod d$, and apply the classical additive large
sieve \cite{MV} on points separated by $\gg D^{-2}$. The integer frequency
norm is at most $m_0\prod H_i$ by Cauchy--Schwarz. If each $s_i$ has a divisor $u_i\ge H_i$ coprime to every $s_j$
with $j\ne i$, then $m_0=1$: modulo $u_i$ the frequency determines
$h_i$, since $Q/s_i$ is a unit and the other terms vanish. This is a use of classical
large sieve, not a new large-sieve theorem. Arbitrary $d$-dependent
phase shifts can align a chosen unit for each $d$. For example, take
one slot with $s_1=1$, $H_1\asymp D^2$ and shift $-1/d$. The term
at $t=1$ alone gives a sum $\gg D H_1^2$ for constant coefficients,
exceeding the asserted fixed-shift bound.

A different calculation shows why it is unsafe to take absolute
values of a genuine coarse Fourier decomposition. Let $L$ be
squarefree, $p$ a positive integer and $r$ a prime not dividing $pL$.
At each prime $\ell\mid L$, let
$q\equiv c_\ell+a_\ell/(z-b_\ell)\pmod\ell$ with $a_\ell\ne0$.
Omit the pole and at most an absolute constant of additional
residues per prime. The local restrictions specify the allowed
set by the Chinese remainder theorem. Put $B=pL$, $m^*(q)=m_p+pz(q)$ with
$0\le z<L$, and $m_p$ a fixed integer with $0\le m_p<p$. Assume allowed density
$X^{-o(1)}$ and polynomial scales in $X$, with
$X^\epsilon\le K\le \sqrt r\,X^{-\epsilon}$ and
$Kr/L\le X^{-\epsilon}$ for a fixed $\epsilon>0$. For fixed
nonzero smooth compactly supported $\Psi$ and $vc\not\equiv0\pmod r$,
define
\[
 L_v(q)=\sum_k\Psi\left(\frac{m^*(q)+Bk}{KB}\right)
                 e_r\left(-\frac{vc}{m^*(q)+Bk}\right),
\]
omitting poles and setting $L_v$ to zero off the allowed set.
With $\widehat L_v(j)=L^{-1}\sum_{q\bmod L} L_v(q)e(-jq/L)$,
\begin{equation}\label{eq:fourier}
 r^{-1}\sum_j|\widehat L_v(j)|\gg X^{-o(1)} K\sqrt L/r^{3/2} .
\end{equation}
Here are the estimates that prove \eqref{eq:fourier}. For the mean square, the
diagonal contributes $K X^{-o(1)}$. For distinct lifts, completing
the two distinct reciprocal poles at $r$ gives a Kloosterman sum
up to finitely many exceptions: $(n+a)/(n+b)$ reduces their
difference to a linear combination of that variable and its inverse.
Weil's bound \cite{Weil} and incomplete-endpoint errors give
$O(X^{o(1)}K^2(r^{-1/2}+r/L))$ after local-mask expansion. The
scale assumptions make this negligible. To bound the Fourier
coefficient at $j$, combine $z+Lk$ into one physical interval
of length $\asymp KL$. With $D_j=L/(L,j)$, completion at $rD_j$
and expansion of inactive unit holes give
\[
 |\widehat L_v(j)|\ll X^{o(1)}\left(\frac K{rD_j}+
                                     \frac{\sqrt{rD_j}}L\right).
\]
The normalized main uses the pure reciprocal Ramanujan mean
at active local factors. More precisely, the zero dual frequency
costs $O(1)$ per active prime before division by the modulus.
Nonzero frequencies satisfy the square-root estimate by the
Kloosterman bound, with a bounded number of exceptions removed.
On inactive primes, expand the forbidden residues by
inclusion--exclusion. Each progression has step coprime to $rD_j$;
its main term scales by the reciprocal step. Summing costs
$X^{o(1)}$ since the number of choices is at most a fixed constant
to the power $\omega(L)$. The smooth completion error comes from
one interval, not $K$ separate completions. In Parseval, the first
term can be absorbed by Cauchy--Schwarz because
$\sum_jD_j^{-2}\le\sum_{d\mid L}d^{-1}=X^{o(1)}$.
Indeed this contribution is at most $X^{o(1)}K^{3/2}/r$,
negligible against the diagonal by a power of $X$. Bound $\sqrt{rD_j}/L\le\sqrt{r/L}$ in the remaining part to
obtain \eqref{eq:fourier}. For $(\log_X K,\log_X L,\log_X r)$ tending to
$(.000146,.4919056100685,.075979)$ this gives a loss exponent of at least
$.132130305034-o(1)$ for an absolute Fourier recombination after
a uniform twisted bound. It does not rule out an estimate retaining
the joint phases; it does not alone control a prime correlation.

\paragraph{AI assistance.}
GPT-6.3 Astra and other AI tools contributed to the research,
proof development, computations, writing and internal checks.
Gemini assisted with revision. These checks are not human peer review.

\end{document}